\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.08in,textheight=8.79in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A resolution of Spiro's signed-tree conjecture},
  pdfauthor={James Chang},
  pdfsubject={Extremal values of the minimum signed Wiener index of a tree},
  pdfkeywords={signed tree, Wiener index, double star, extremal graph theory}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Z}{\mathbb Z}

\definecolor{treeink}{RGB}{24,66,82}
\tikzset{
  tree diagram/.style={font=\small,line cap=round,line join=round},
  twig/.style={draw=black!75,line width=.75pt},
  dot A/.style={circle,draw=treeink,fill=treeink,line width=.8pt,
    inner sep=0pt,minimum size=6pt},
  dot B/.style={dot A,fill=white},
  named A/.style={dot A,text=white,minimum size=16pt},
  named B/.style={dot B,text=black,minimum size=16pt},
  path edge/.style={draw=treeink,line width=1.65pt},
  edge sign/.style={midway,fill=white,inner sep=1.5pt,font=\small},
  mutual/.style={draw=treeink,line width=1.1pt,
    {Stealth[length=5pt,width=4pt]}-{Stealth[length=5pt,width=4pt]}}
}

\begin{document}
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\title[A resolution of Spiro's signed-tree conjecture]
  {A resolution of Spiro's signed-tree conjecture}
\author{James Chang}
\date{}

\begin{abstract}
For a tree $T$ with edge signs in $\{-1,1\}$, the signed Wiener index
is the sum over unordered vertex pairs of the absolute value of the
sum of signs along their path. Let $W_*(T)$ denote its minimum over
all signings. We prove that the maximum of $W_*(T)$ over $n$-vertex trees is
$\lfloor(7n^2-20n+24)/12\rfloor$ for $n\ge5$. The balanced double
star is the unique maximizer up to isomorphism for $n\ge8$, and we
determine all ties for smaller orders. The key step is a comparison
with a double star that accounts for both the cost of paths crossing
a chosen edge and the savings on paths confined to either side.
This proves the upper inequality in Spiro's signed-tree conjecture.
Combined with known results on the lower inequality, our theorem
shows that both inequalities hold for all trees of order $n$ exactly
when $1\le n\le29$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a finite tree and $\sigma:E(T)\to\{-1,1\}$ a signing.
For vertices $i,j$, let $P_{ij}$ be their unique path and put
\[
 d_\sigma(i,j)=\left|\sum_{e\in E(P_{ij})}\sigma(e)\right|.
\]
We call $d_\sigma(i,j)$ the cost of the pair. Each edge contributes
the same sign in either direction. The \emph{signed Wiener index}
of $(T,\sigma)$ and the \emph{minimum signed Wiener index} of $T$ are
\[
 W_\sigma(T)=\sum_{\{i,j\}\in\binom{V(T)}{2}}d_\sigma(i,j),
 \qquad W_*(T)=\min_\sigma W_\sigma(T).
\]

Spiro \cite[Conjecture~6.4 in the preprint]{Spiro} conjectured that
every tree $T$ of order $n$ satisfies
\begin{equation}\label{eq:conjecture}
 W_*(P_n)\le W_*(T)\le\max_{D\in\mathcal D_n}W_*(D),
\end{equation}
where $P_n$ is the path and $\mathcal D_n$ consists of the trees of
order $n$ in which at most two vertices together meet every edge.
Spiro calls these trees double stars. We show that for $n\ge2$
every maximizer has two \emph{adjacent} vertices meeting every edge,
as in the narrower definition of a double star used in \cite{Weisstein}.

Write $D_{p,q}$ for the tree formed by attaching $p$ and $q$ leaves
to the respective ends of an edge, where $p,q\ge0$ and $p+q=n-2$.
The star is $S_n=D_{0,n-2}$. The \emph{balanced double star} is
$D_{p,q}$ with $|p-q|\le1$, determined up to isomorphism by $n$.
Put
\[
 H_n=\frac{7n^2-20n+24}{12}.
\]

\begin{theorem}\label{thm:main}
For every $n\ge5$, the maximum of $W_*(T)$ over trees of order $n$
is $\lfloor H_n\rfloor$. The balanced double star attains the maximum
and is the unique maximizer up to isomorphism for $n\ge8$.
The only additional maximizers are $S_n$ for $n=5,6,7$ and $D_{1,4}$
for $n=7$.
\end{theorem}

Figure~\ref{fig:extremal} shows the transition to uniqueness.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tree diagram]
  \foreach \angle in {0,60,...,300}{
    \draw[twig] (0,0) -- (\angle:1.06) node[dot B] {};
  }
  \node[dot A] at (0,0) {};
  \node at (0,-1.39) {$S_7$};
  \begin{scope}[xshift=3.45cm]
    \draw[twig] (-1.56,0) node[dot B] {} -- (-.51,0) -- (.51,0);
    \foreach \angle in {-75,-25,25,75}{
      \draw[twig] (.51,0) -- ++(\angle:1.1) node[dot A] {};
    }
    \node[dot A] at (-.51,0) {};
    \node[dot B] at (.51,0) {};
    \node at (0,-1.39) {$D_{1,4}$};
  \end{scope}
  \foreach \shiftx/\leftcount in {7/2,10.95/3}{
    \begin{scope}[xshift=\shiftx cm]
      \draw[twig] (-.51,0) -- (.51,0);
      \foreach \angle in {-55,0,55}{
        \draw[twig] (.51,0) -- ++(\angle:1.1) node[dot A] {};
      }
      \foreach \angle in {125,235}{
        \draw[twig] (-.51,0) -- ++(\angle:1.1) node[dot B] {};
      }
      \ifnum\leftcount=3
        \draw[twig] (-.51,0) -- (-1.61,0) node[dot B] {};
      \fi
      \node[dot A] at (-.51,0) {};
      \node[dot B] at (.51,0) {};
      \node at (0,-1.39) {$D_{\leftcount,3}$};
    \end{scope}
  }
  \draw[black!55] (-1.2,-1.74) -- ++(0,-.11) -| (8.72,-1.74);
  \draw[black!55] (9.23,-1.74) -- ++(0,-.11) -| (12.67,-1.74);
  \node at (3.76,-2.18) {$n=7,\quad W_*=18$};
  \node at (10.95,-2.18) {$n=8,\quad W_*=26$};
\end{tikzpicture}
\caption{All maximizers up to isomorphism at orders seven and eight.
Filled and open vertices distinguish the two bipartition classes
throughout the figures.}
\label{fig:extremal}
\end{figure}

For $\mathcal D_n$, Orden \cite[Theorems~2 and~3, Table~1]{Orden}
obtained the formula for $n\ge5$, uniqueness for $n\ge8$, and the
small-order ties. Orden also checked the bound for all trees with
$5\le n\le28$ by computer. Our proof treats arbitrary trees without
enumeration.

\begin{corollary}\label{cor:resolution}
The upper inequality in \eqref{eq:conjecture} holds for every $n\ge1$.
Both inequalities hold for all trees of order $n$ if and only if
$1\le n\le29$.
\end{corollary}

\begin{proof}
For $n\ge5$ the upper bound follows from Theorem~\ref{thm:main}
since the balanced double star belongs to $\mathcal D_n$. For $n\le4$
every tree belongs to $\mathcal D_n$. For the lower bound, alternating
signs on $P_n$ attain the parity lower bound on each path, so
$W_*(P_n)=\lfloor n^2/4\rfloor$. Orden \cite[Theorem~1]{Orden} verified
the lower inequality by computer through order~29. Guo, Wang and Wang
\cite[Theorem~1]{Guo} gave counterexamples for every $n\ge30$.
\end{proof}

\subsection*{Proof outline}
An edge $uv$ determines a double star with centers $u,v$ and the
same bipartition as $T$. When $uv$ is positive, the index of this
double star is a quadratic in the numbers of negative leaf edges
at the two centers (Section~\ref{sec:double}).
The difficulty is to transfer a low-cost signing back to $T$ while
controlling paths that stay on one side of $uv$.

The signing lemma of Section~\ref{sec:rooted} allows each count to
change during the transfer. The savings on paths within a component
compensate for the resulting quadratic error. In
Section~\ref{sec:edge} we use this trade-off to bound $W_*(T)$ by
the comparison index less an explicit term that vanishes only for
a double star. Section~\ref{sec:orientation} uses the bipartition
to select an edge or to find a root at which alternating signs suffice.

\section{The quadratic for a double star}\label{sec:double}

Consider $D_{p,q}$ with centers $u,v$ in bipartition classes of sizes
$A=q+1$ and $B=p+1$, respectively. Reversing all signs preserves
the index, so assume $\sigma(uv)=1$. Let $X,Y$ count the negative
leaf edges at $u,v$, respectively, and put
\[
 k=\frac{n-1}{3},\qquad K=\lfloor n/3\rfloor,\qquad
 Q_n(X,Y)=(X-k)^2+(X-k)(Y-k)+(Y-k)^2.
\]

We record the calculation of \cite[Section~3]{Orden} in the form
needed below. Each edge contributes one. A leaf and the opposite
center cost two precisely when the leaf edge is positive. Leaves at
the same center cost two if their signs agree and zero otherwise.
Leaves at opposite centers cost one, plus two if both signs are
positive. Thus the index is
\begin{align}
 F(X,Y)
 &=n-1+2(p-X+q-Y)+pq+2(p-X)(q-Y) \notag\\
 &\quad+2\left[\binom X2+\binom{p-X}2+\binom Y2+\binom{q-Y}2\right]\notag\\
 &=(n-1)(n-2)+AB+2\bigl[X^2+XY+Y^2-(n-1)(X+Y)\bigr]\notag\\
 &=H_n-\frac{(A-B)^2}{4}-\frac23+2Q_n(X,Y).
 \label{eq:cost}
\end{align}
Every integer pair in $[0,p]\times[0,q]$ occurs. We will use two
facts about $Q_n$. It is nonnegative, with its only zero at $(k,k)$,
and $Q_n(K,K)=3(K-k)^2\le1/3$ since $|K-k|\le1/3$.

\begin{lemma}\label{lem:witness}
For $n\ge5$ the balanced double star has minimum $\lfloor H_n\rfloor$.
The star has the same minimum for $n=5,6,7$ and a smaller one for
$n\ge8$. Also $W_*(D_{1,4})=18=\lfloor H_7\rfloor$.
\end{lemma}

\begin{proof}
For the balanced double star, $|A-B|\le1$ and
$\min(p,q)=\lfloor(n-2)/2\rfloor\ge K$. Hence \eqref{eq:cost} gives
\[
 H_n-1<H_n-\frac14-\frac23\le W_*(D_{p,q})\le F(K,K)\le H_n.
\]
Integrality proves the first assertion. On $S_n$, splitting the leaf
signs as evenly as possible minimizes the number of equally signed
pairs, giving $W_*(S_n)=\lceil(n-1)^2/2\rceil$.
This yields $8,13,18$ at orders $5,6,7$, respectively, while for
$n\ge8$ we have
\[
 H_n-W_*(S_n)\ge H_n-\frac{(n-1)^2+1}{2}
 =\frac{(n-2)(n-6)}{12}\ge1 .
\]
For $D_{1,4}$, $k=2$ and $X\le1$, so $Q_7(X,Y)$ is a positive
integer. It equals one at $(1,2)$, giving $F(1,2)=18$.
\end{proof}

At orders $1,2,3$ the maxima are $0,1,2$, respectively. At order
four the only trees are $P_4$ and $S_4$, with minima four and five.
Only at $n=4$ does $\lfloor H_n\rfloor$ differ from the maximum.

\section{A signing lemma for rooted trees}\label{sec:rooted}

We first describe how to control the cost within one component of a
cut. Fix a proper two-coloring of a rooted tree, calling the colors
\emph{even} and \emph{odd}. The root may have either color, since we
keep the coloring fixed when passing to a subtree. Assign height $0$
to every even vertex and height $1$ or $-1$ to each odd vertex. Give
the edge from parent $i$ to child $j$ the sign $h(j)-h(i)$. If $w$
is the lowest common ancestor of $i,j$, telescoping along the two
paths from $w$ gives
\begin{equation}\label{eq:height}
 d_\sigma(i,j)=|h(i)+h(j)-2h(w)|.
\end{equation}

Let $O$ be the set of odd vertices, $a=|O|$, and
$x=|\{i\in O:h(i)=1\}|$. If all vertices in $O$ were leaves at a
common even root, the pair $\{i,j\}\subseteq O$ would cost
$|h(i)+h(j)|$. Define the saving on these pairs, in units of two, by
\[
 G=\frac12\sum_{\{i,j\}\in\binom O2}
       \bigl(|h(i)+h(j)|-d_\sigma(i,j)\bigr).
\]
By \eqref{eq:height}, a pair contributes zero if $w$ is even. If $w$
is odd, it contributes $1$ when $h(i)=h(j)=h(w)$ and $-1$ otherwise.
For an even vertex $z$, let $M_z$ count the odd vertices $i$ with
$d_\sigma(i,z)=3$. This occurs precisely when their lowest common
ancestor is odd and has height $-h(i)$. All other odd vertices are
at cost one from $z$, so
\begin{equation}\label{eq:mixed}
 \sum_{i\in O} d_\sigma(i,z)=a+2M_z.
\end{equation}

\begin{lemma}[Targeted signing]\label{lem:target}
For every real $r\in[0,a]$ the heights can be chosen so that
\begin{equation}\label{eq:target}
 G\ge (x-r)^2-\dist(r,\Z)^2,\qquad
 M_z\le\min\{x,a-x\}\quad\text{for every even }z .
\end{equation}
If $r\le a/2$, we may also require $x\le a/2$.
\end{lemma}

\begin{proof}
We induct on the number of vertices. If $a\le1$, choose $x$ to be
a nearest integer to $r$, rounding a tie down. Then $G=0$ and
$M_z=0$ for every even $z$.

Negating all heights preserves $G$ and every $M_z$ and replaces $x$
by $a-x$. It therefore suffices to treat $r\le a/2$, since a signing
for $a-r$ gives one for $r$ by negation. Moreover, when $r\le a/2$
and $x>a/2$, this operation cannot increase the error $|x-r|$.

\emph{Even root.}
Distribute $r$ among the child subtrees in any order, filling each
up to its number of odd vertices before proceeding to the next.
In subtrees assigned zero or their full capacity, make all odd
heights negative or positive, respectively. Such a subtree has
nonnegative saving and all its mixed counts $M_z$ vanish. Pairs in
different subtrees have even lowest common ancestor, so their
contributions to $G$ and to the mixed counts are zero.

If no subtree receives a partial target, then $x=r$ and we are done.
Otherwise there is exactly one such subtree. Apply induction there.
Its target differs from $r$ by an integer, and its signed error is
$x-r$. This proves the first inequality in \eqref{eq:target}. The
second follows since neither sign count in the subtree exceeds its
counterpart in the whole tree. Negate all heights if necessary.

\emph{Odd root.}
Give the root height $-1$. Partition $O$ into the singleton root and
the sets of odd vertices in the child subtrees. Write $a_i$ for the
part sizes and $m_0=\max_i a_i$. If $m_0\le a-r$, give all odd
vertices height $-1$. Each pair in distinct parts has the root as
lowest common ancestor and contributes one to $G$. Thus
\[
 G\ge\frac12\left(a^2-\sum_i a_i^2\right)
 \ge\frac{a(a-m_0)}2\ge\frac{ar}2\ge r^2 ,
\]
and all $M_z$ vanish.

Otherwise a child subtree contains $m_0>a-r\ge a/2$ odd vertices.
Let $t=a-m_0$ and give all $t$ odd vertices outside this subtree
height $-1$. Inside, apply induction at target $r-t$. This is
permitted since $0<r-t\le(m_0-t)/2\le m_0/2$. We obtain
$x\le m_0/2$ positive heights. Each outside odd vertex forms
$m_0-x$ pairs of contribution $1$ and $x$ pairs of contribution
$-1$ with the subtree. Pairs wholly outside contribute nonnegatively.
Consequently
\begin{align*}
 G&\ge (x-r+t)^2-\dist(r-t,\Z)^2+t(m_0-2x)\\
  &=(x-r)^2-\dist(r,\Z)^2+t(a-2r),
\end{align*}
as $t$ is integral. The last term is nonnegative. For an even vertex
inside the subtree, induction bounds $M_z$ by $x$, and outside odd
vertices add nothing. For an even vertex outside, only the $x$
positive vertices inside can contribute. In both cases
$M_z\le x=\min\{x,a-x\}$.
\end{proof}

The rounding term in \eqref{eq:target} lets us compare the number
$X=a-x$ of negative heights with an integer minimizer.

\begin{corollary}\label{cor:quadratic}
For any monic real quadratic $f$ there is a choice of
heights satisfying the mixed bounds in \eqref{eq:target} and
\[
 f(X)-G\le\min_{j\in\{0,\ldots,a\}}f(j).
\]
\end{corollary}

\begin{proof}
Write $f(s)=(s-c)^2+d$. If $0\le c\le a$, use target $r=a-c$.
Then $(x-r)^2=(X-c)^2$ and $\dist(r,\Z)=\dist(c,\Z)$. The minimum
on the right is $d+\dist(c,\Z)^2$, so \eqref{eq:target} gives the
claim. Otherwise take $X$ to be the endpoint of $[0,a]$ nearest to
$c$. All odd heights then agree, giving $G\ge0$ and $M_z=0$.
\end{proof}

\section{Comparison across an edge}\label{sec:edge}

Fix an edge $uv$ of $T$. Root the components of $T-uv$ at $u$ and $v$,
respectively. On each side, parity now refers to distance from its
own root. Let $a,b$ count the odd vertices on the two sides and let
$C,D$ count the even vertices other than the roots, in the same order.
The global bipartition classes containing $u,v$ have sizes
\begin{equation}\label{eq:classes}
 A=b+C+1,\qquad B=a+D+1.
\end{equation}
A branch on one side is a component left after removing its root.
Write $C_i$ for the numbers of even vertices in the branches at $u$
and $D_i$ for the analogous counts at $v$. Define
\[
 J_C=\sum_{i<j}C_iC_j,\qquad J_D=\sum_{i<j}D_iD_j,\qquad J=J_C+J_D.
\]

\begin{proposition}[Edge bound]\label{prop:edge}
Let $F$ be the cost in \eqref{eq:cost} for $D_{B-1,A-1}$.
For any integers $0\le X_0\le a$ and $0\le Y_0\le b$,
\begin{equation}\label{eq:edge}
 W_*(T)\le F(X_0,Y_0)-2(C+D+CD+J).
\end{equation}
\end{proposition}

\begin{proof}
Give $uv$ sign $+1$ and use height signings on the two sides.
Let $x,y$ be the positive counts, $X=a-x$, $Y=b-y$ the negative
counts, and $G_u,G_v$ the corresponding savings in units of two.
For now assume only the bounds on $M_z$ in \eqref{eq:target}.

Construct a signed double star on the same vertices, retaining $uv$.
Each odd vertex becomes a leaf at its own root with edge sign equal
to its height. Each even nonroot vertex becomes a leaf at the
\emph{opposite} root with positive edge sign. By \eqref{eq:classes}
the leaf populations are $B-1,A-1$, so the comparison index is
$F(X,Y)$. Figure~\ref{fig:compare} gives an example.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tree diagram]
  \foreach \shiftx in {0,6.7}{
    \begin{scope}[xshift=\shiftx cm]
      \node[named A] (u) at (-.70,0) {$u$};
      \node[named B] (v) at ( .70,0) {$v$};
      \node[named B] (p) at (-2.05, 1.08) {$p$};
      \node[named B] (r) at (-2.05,-1.08) {$r$};
      \node[named A] (s) at ( 2.05, 1.08) {$s$};
      \node[named A] (t) at ( 2.05,-1.08) {$t$};
      \draw[twig] (u) -- node[edge sign] {$+$} (v);
      \draw[twig] (u) -- node[edge sign] {$+$} (r);
      \draw[twig] (v) -- node[edge sign] {$+$} (s);
      \draw[twig] (v) -- node[edge sign] {$-$} (t);
      \ifdim\shiftx pt=0pt
        \node[named A] (z) at (-3.45, 1.08) {$z$};
        \node[named B] (q) at (-3.45,-.58) {$q$};
        \draw[twig] (u) -- node[edge sign] {$-$} (p);
        \draw[path edge] (p) -- node[edge sign] {$+$} (z);
        \draw[path edge] (z) -- node[edge sign] {$-$} (q);
        \node at (-.70,-1.77) {$d_\sigma(p,q)=|1-1|=0$};
      \else
        \node[named A] (z) at ( 2.46,0) {$z$};
        \node[named B] (q) at (-2.46,0) {$q$};
        \draw[twig] (v) -- node[edge sign] {$+$} (z);
        \draw[path edge] (p) -- node[edge sign] {$-$} (u);
        \draw[path edge] (u) -- node[edge sign] {$-$} (q);
        \node at (0,-1.77) {$d_\tau(p,q)=|{-1}-1|=2$};
      \fi
    \end{scope}
  }
  \draw[-{Stealth[length=5pt]},semithick] (2.55,0) -- (3.71,0);
\end{tikzpicture}
\caption{The comparison at $uv$ preserves the bipartition. The heavy
path joins $p$ and $q$. Moving $z$ to $v$ and $q$ to $u$ increases
the cost of exactly three pairs, $\{p,q\}$, $\{u,z\}$ and $\{r,z\}$,
by two each. Thus $W_\sigma(T)=24$ and the displayed signing $\tau$
of $D_{3,3}$ has cost $F(2,1)=30$.}
\label{fig:compare}
\end{figure}

We compute the savings relative to the comparison double star.
\begin{itemize}
\item For odd pairs on the same side the total saving is
$2(G_u+G_v)$ by definition.
\item Each even nonroot vertex costs zero against its own root
instead of two. Two even nonroot vertices on opposite sides cost one
instead of three. On the same side their comparison cost is two, and
their actual cost is at most two by \eqref{eq:height}, with cost zero
in different branches. These pairs save at least $2(C+D+CD+J)$.
\item For an even nonroot vertex $z$ on the $u$-side, the cost to
all odd vertices on that side is $a+2M_z$ by \eqref{eq:mixed}.
In the double star $z$ is a positive leaf at $v$, so its cost to the
same vertices is $a+2x$. Since $M_z\le x$, there is no increase.
The same argument applies on the $v$-side.
\item The remaining costs agree. For example, an odd vertex $i$
and an even nonroot vertex on the opposite side cost $|h(i)+1|$ in
both trees. For two odd vertices on opposite sides the cost in both
trees is $|h(i)+1+h(j)|$.
\end{itemize}
It follows that
\begin{equation}\label{eq:before}
 W_\sigma(T)\le F(X,Y)-2(G_u+G_v+C+D+CD+J).
\end{equation}

We now choose the heights. By \eqref{eq:cost}, $F/2$ is a monic
quadratic in each variable separately. Apply
Corollary~\ref{cor:quadratic} first to $F(\,\cdot\,,Y_0)/2$ on the
$u$-side. With the resulting count $X$ fixed, apply it to
$F(X,\,\cdot\,)/2$ on the $v$-side. We obtain successively
\[
 F(X,Y_0)-2G_u\le F(X_0,Y_0),\qquad
 F(X,Y)-2G_v\le F(X,Y_0).
\]
The second choice preserves $G_u$. Combining both bounds with
\eqref{eq:before} gives~\eqref{eq:edge}.
\end{proof}

\begin{corollary}\label{cor:large}
If some edge satisfies $a,b\ge K$, then $W_*(T)\le\lfloor H_n\rfloor$,
with equality only for a balanced double star.
\end{corollary}

\begin{proof}
Take $X_0=Y_0=K$ in \eqref{eq:edge}. Since $Q_n(K,K)\le1/3$,
\eqref{eq:cost} gives
\[
 W_*(T)\le H_n-\frac{(A-B)^2}{4}-2(C+D+CD+J).
\]
Since $H_n-\lfloor H_n\rfloor<1$, equality with $\lfloor H_n\rfloor$
requires $C=D=0$ and $|A-B|\le1$. Neither side then has a vertex at
distance two from its root. All nonroot vertices are therefore leaves,
and their populations $B-1,A-1$ differ by at most one.
\end{proof}

\section{Choosing the edge or the root}\label{sec:orientation}

Suppose $n\ge6$ and $T$ is not a star. Both color classes then have
at least two vertices. We seek an edge satisfying
Corollary~\ref{cor:large}. Viewed from $u$, the number $b$ in
that corollary counts vertices of the same color as $u$ in the
branch toward $v$. This suggests directing an arrow toward any
branch with at least $K$ such vertices. The second rule below ensures
that at a vertex without an outgoing arrow the opposite color class
can be split nearly evenly by taking whole branches.

More precisely, at each vertex call its own color class $\mathcal A$
and the other $\mathcal B$, of sizes $A$ and $B$. Let $A_i,B_i$
be their populations in the branches obtained by deleting the vertex.
Set $m=K-1$ and apply the following rules in order.

\begin{enumerate}
\item If some $A_i\ge K$, draw an arrow to the neighbor in any such
branch. Call this an arrow of type~1.
\item Otherwise, if some $B_i>2B/3$, draw an arrow to the neighbor in
that branch. Call this an arrow of type~2.
\item Otherwise, leave the vertex without an outgoing arrow.
\end{enumerate}

\begin{lemma}\label{lem:sink}
If a vertex has no outgoing arrow, then $W_*(T)\le\lfloor H_n\rfloor$.
Equality is possible only for $n=7$ and $T\cong D_{1,4}$.
\end{lemma}

\begin{proof}
Root the tree at the given vertex. Assign height zero to vertices in
$\mathcal A$ and a common height $\epsilon_i\in\{-1,1\}$ to the vertices
of $\mathcal B$ in branch $i$. Thus edge signs alternate down each
branch. Choose the $\epsilon_i$ to minimize
$\delta=|\sum_i\epsilon_i B_i|$ and negate them all if necessary
to make the sum nonnegative. The numbers of vertices at heights
$1$ and $-1$ are then $B_\pm=(B\pm\delta)/2$.

By \eqref{eq:height} every opposite-color pair costs one. Pairs in
$\mathcal A$ cost at most two within a branch and zero otherwise.
Pairs in $\mathcal B$ cost at most two when their heights agree and
zero otherwise. Hence
\begin{align}
 W_\sigma(T)&\le AB+2\sum_i\binom{A_i}{2}
               +2\binom{B_+}{2}+2\binom{B_-}{2}\notag\\
       &=AB+\frac{B^2+\delta^2}{2}+\sum_i A_i^2-n+1=:U .
       \label{eq:sink}
\end{align}
Since the root has no outgoing arrow, $B_i\le2B/3$ for every $i$.
There is a subcollection of branches with total $\mathcal B$-population
in $[B/3,2B/3]$. A single branch in that interval suffices. Otherwise
every $B_i<B/3$, so the first partial sum reaching $B/3$ is less
than $2B/3$. Giving this subcollection one sign and its complement
the other shows that $\delta\le B/3$. Also $A_i\le m$ for all $i$,
so
\[
 \sum_i A_i^2\le(A-1)\min\{m,A-1\}.
\]

We first show that $U\le H_n$. For $A\ge n/3$, use $m\le n/3-1$ in
\eqref{eq:sink} and substitute $B=n-A$ to obtain
\[
 H_n-U\ge\frac{(4A-n)^2}{36}+A-\frac n3\ge0.
\]
For $2\le A\le n/3$, use $(A-1)^2$ for the sum of squares. This gives
\[
 H_n-U\ge\frac{n^2}{36}-\frac{2n}{3}+\frac{nA}{9}
                      -\frac{5A^2}{9}+2A .
\]
The right side is concave in $A$ and its endpoint values are
$(n-8)^2/36$ and $n^2/324$.

To exclude equality after rounding, first suppose some $B_i\ge2$.
The neighbor of the root in branch $i$ lies in $\mathcal B$.
Its path to each of the other $B_i-1$ vertices of $\mathcal B$
in that branch consists of an even number of alternating edges.
Each such pair costs zero, although \eqref{eq:sink} counts two.
Consequently
\[
 W_*(T)\le W_\sigma(T)\le U-2\sum_i(B_i-1)\le H_n-2 .
\]

Otherwise every $B_i=1$, since each branch contains a neighbor of the
root. Now $\delta\le1$. Using $\sum_i A_i^2\le(A-1)(n/3-1)$ in
\eqref{eq:sink} and completing the square gives
\[
 H_n-U\ge\frac{(n-2(A+1))^2}{12}+\frac{(A+1)^2}{6}-1.
\]
The right side is at least one if $A\ge3$ or if $A=2$ and $n\ge9$.
It remains to consider $A=2$ and $6\le n\le8$. Every vertex of
$\mathcal B$ is a neighbor of the root, and the second vertex of
$\mathcal A$ is adjacent to exactly one of them. Thus
$T\cong D_{1,n-3}$. Here $\sum_i A_i^2=1$ and $\delta$ is zero or one
according as $B$ is even or odd. Substitution gives
$U=B+\lceil B^2/2\rceil$, with values $12,18,24$ for $n=6,7,8$,
respectively. The corresponding values of $\lfloor H_n\rfloor$ are
$13,18,26$, leaving only $D_{1,4}$ at order seven.
\end{proof}

\subsection*{Mutual arrows}
If every vertex has an outgoing arrow, following arrows eventually
produces a directed cycle. Since the underlying graph is a tree,
this cycle consists of two opposite arrows on one edge $uv$. Use the
notation of Section~\ref{sec:edge}, with $u$ in the class of size $A$
and $v$ in the class of size $B$.

The two arrows must have the same type. Indeed, if $u$ points to $v$
by rule~1, the $v$-side contains $b\ge K$ vertices of the color of
$u$. If $v$ points to $u$ by rule~2, the $u$-side contains more
than $2A/3$ vertices of that color. This implies
$b<A/3\le(n-2)/3\le K$, a contradiction. Interchanging the endpoints
handles the reverse case. Two arrows of type~1 give $a,b\ge K$,
so Corollary~\ref{cor:large} applies. Figure~\ref{fig:arrows}
illustrates both possibilities for the same class sizes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[tree diagram]
  \begin{scope}
    \foreach \side/\nearclass/\farclass in {-1/B/A,1/A/B}{
      \begin{scope}[xscale=\side]
        \foreach \y in {-1.05,-.35,.35,1.05}{
          \draw[twig] (.74,0) -- (1.86,\y);
        }
        \foreach \y in {-1.05,1.05}{
          \draw[twig] (1.86,\y) -- (2.92,\y) node[dot \farclass] {};
        }
        \foreach \y in {-1.05,-.35,.35,1.05}
          \node[dot \nearclass] at (1.86,\y) {};
      \end{scope}
    }
    \node at (0,-1.59) {Type~1\qquad $a=b=4,\quad C=D=2$};
  \end{scope}
  \begin{scope}[xshift=7.35cm]
    \foreach \side/\nearclass/\farclass in {-1/B/A,1/A/B}{
      \begin{scope}[xscale=\side]
        \foreach \row in {-1,1}{
          \begin{scope}[yscale=\row]
            \draw[twig] (.74,0) -- (1.86,.67);
            \draw[twig] (2.92,.24) -- (1.86,.67) -- (2.92,1.10);
            \node[dot \nearclass] at (1.86,.67) {};
            \node[dot \farclass] at (2.92,.24) {};
            \node[dot \farclass] at (2.92,1.10) {};
          \end{scope}
        }
      \end{scope}
    }
    \node at (0,-1.59) {Type~2\qquad $a=b=2,\quad C=D=4$};
  \end{scope}
  \foreach \shiftx in {0,7.35}{
    \begin{scope}[xshift=\shiftx cm]
      \node[dot A,label=above:$u$] (u) at (-.74,0) {};
      \node[dot B,label=above:$v$] (v) at ( .74,0) {};
      \draw[mutual] (u) -- (v);
    \end{scope}
  }
\end{tikzpicture}
\caption{Mutual arrows at $uv$ for $n=14$, $A=B=7$ and $K=4$.
On the left, each endpoint sees four vertices of its own color
across $uv$. On the right, no branch at either endpoint contains
more than two vertices of its own color, but five vertices of the
opposite color lie across $uv$, and $5>2\cdot7/3$. Only the arrows
at $u$ and $v$ are shown.}
\label{fig:arrows}
\end{figure}

\begin{lemma}\label{lem:two}
If the arrows along $uv$ are both of type~2, then $W_*(T)\le H_n-2$.
\end{lemma}

\begin{proof}
The two type~2 conditions give $a<B/3$ and $b<A/3$, so $a,b\le m$.
Since neither endpoint had a type~1 choice, every $C_i,D_i$ is also
at most $m$.

For nonnegative parts $c_i\le m$ of total size $S$, we claim that
\begin{equation}\label{eq:parts}
 \sum_{i<j}c_ic_j\ge m(S-m)_+,\qquad z_+=\max(z,0).
\end{equation}
To see this, append a part $c$ to parts of total size $s$. The sum on
the left increases by $cs$. For $s\ge m$ this is at least $cm$. For
$s<m$ we have $cs-m(s+c-m)=(m-s)(m-c)\ge0$. Together with
nonnegativity this proves \eqref{eq:parts} by induction.
Applying it to the parts $b,C_1,C_2,\ldots$ and $a,D_1,D_2,\ldots$
and using \eqref{eq:classes} gives
\begin{equation}\label{eq:spread}
 bC+J_C\ge m(A-K)_+,\qquad aD+J_D\ge m(B-K)_+.
\end{equation}

Apply Proposition~\ref{prop:edge} with $X_0=a$ and $Y_0=b$.
Using $a+b=n-2-C-D$ and \eqref{eq:classes} in \eqref{eq:cost}, we get
\begin{align*}
 W_*(T)
 &\le F(a,b)-2(C+D+CD+J)\\
 &=n^2-3n+4-AB-2\bigl(bC+J_C+aD+J_D\bigr).
\end{align*}
Thus \eqref{eq:spread} gives $12(H_n-W_*(T))\ge L(A)$, where
$B=n-A$ and
\begin{equation}\label{eq:L}
 L(A)=-5n^2+12AB+16n-24
       +24(K-1)\bigl[(A-K)_++(B-K)_+\bigr].
\end{equation}
By symmetry take $2\le A\le n/2$. On $[K,n/2]$ the sum of the
positive parts is constant and $AB=A(n-A)$ is nondecreasing.
On $[2,K]$ we have
\[
 L(A)-L(2)=12(A-2)(n-A-2K)\ge0,
\]
since $n\ge3K$. The minimum is therefore $L(2)$. Substituting the
three possible residues of $n$ in \eqref{eq:L} gives
\[
 L(2)=
 \begin{cases}
 3K^2+24K-24 & \text{if }n=3K,\\
 3K^2+18K-13 & \text{if }n=3K+1,\\
 3K^2+12K-12 & \text{if }n=3K+2 .
 \end{cases}
\]
Each expression is at least $24$ for $K\ge2$, proving
$H_n-W_*(T)\ge2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:witness} gives the asserted values for the balanced
double star, the star, and $D_{1,4}$. For a nonstar on five vertices,
take an edge with neither endpoint a leaf, for instance an internal
edge of a longest path. It has $a,b\ge1=K$, so
Corollary~\ref{cor:large} applies.

For a nonstar on at least six vertices, apply the arrow rules.
If a vertex has no outgoing arrow, Lemma~\ref{lem:sink} gives the bound
and allows equality only for $D_{1,4}$. Otherwise a mutual edge
exists. Two type~1 arrows force a balanced double star in the equality
case by Corollary~\ref{cor:large}, and two type~2 arrows exclude
equality by Lemma~\ref{lem:two}. These cases exhaust all trees.
For $n\ge8$ only the balanced double star remains. Its leaf counts
are determined up to interchange by their sum $n-2$, proving uniqueness
up to isomorphism.
\end{proof}

\section*{Formal verification}
Theorem~\ref{thm:main} and the classification for $n<5$ have been
verified in Lean~4. The
\href{https://github.com/jamesyc/proofs/tree/185af483f47172b504de96134aecc8beb050949f/Spiro}
{formalization on GitHub} sums over ordered pairs and therefore uses
$2W_\sigma(T)$. It does not cover the lower-bound results cited in
Corollary~\ref{cor:resolution}.

\subsection*{Disclosure}
The author used OpenAI's ChatGPT to generate the proof and its
Lean formalization and to draft and review the manuscript.


\begin{thebibliography}{9}
\raggedright
\bibitem{Guo}
S.~Guo, W.~Wang and C.~Wang,
\href{https://doi.org/10.1016/j.amc.2022.127577}
{\emph{Disproof of a conjecture on the minimum Wiener index of signed trees}},
Appl. Math. Comput. \textbf{439} (2023), 127577.
\href{https://arxiv.org/abs/2208.01984}{arXiv:2208.01984}.

\bibitem{Orden}
T.~S.~Orden, \emph{Spiro's lower bound for the signed Wiener index of
trees holds exactly up to 29 vertices}, preprint, 2026,
\href{https://aixiv.online/abs/2612.05118}{aiXiv:2612.05118}.
Programs, certificates and outputs,
\href{https://doi.org/10.5281/zenodo.24095621}{doi:10.5281/zenodo.24095621}.

\bibitem{Spiro}
S.~Spiro,
\href{https://doi.org/10.1016/j.amc.2021.126755}
{\emph{The Wiener index of signed graphs}},
Appl. Math. Comput. \textbf{416} (2022), 126755.
\href{https://arxiv.org/abs/2106.11869v1}{arXiv:2106.11869v1}.

\bibitem{Weisstein}
E.~W.~Weisstein,
\href{https://mathworld.wolfram.com/SpirosSigned-TreeConjecture.html}
{\emph{Spiro's Signed-Tree Conjecture}}, MathWorld---A Wolfram Web Resource,
accessed December 20, 2026.
\end{thebibliography}
\end{document}